\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[colorlinks,linkcolor=crossblue,citecolor=citegreen,
 urlcolor=urlpurple,breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Linear independence of Lambert sums for ordered sequences of prime colors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}

\title{Linear independence of Lambert sums\\for ordered sequences of prime colors}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
Color the primes with finitely many colors, using each color infinitely
often and allowing some primes to remain uncolored. For each nonempty
finite sequence of colors, sum \(1/(b^n-1)\) over products \(n\) of
distinct primes whose colors, read in increasing order of the primes,
give that sequence. For each integer \(b\ge2\) we prove that these sums
and \(1\) are linearly independent over \(\Q\). In particular,
the red--blue and blue--red sums have irrational difference.
We also prove that one may adjoin a Lambert sum with bounded nonzero
integer weights over an infinite set of composite exponents if their
numbers of prime factors, counted with multiplicity, are bounded
and each prime divides only finitely many of the exponents.
\end{abstract}

\section{Which prime comes first?}

Suppose \(p<q\) are primes with \(pq\equiv3\pmod4\). One prime
is \(1\) modulo \(4\), the other \(3\) modulo \(4\). Color primes
in the class \(1\) red and those in the class \(3\) blue. Add a term when the smaller prime is
red and subtract it when the smaller prime is blue. Could the result
\[
 \underbrace{\sum_{\substack{p<q\\p\equiv1,\ q\equiv3\ (4)}}
            \frac1{2^{pq}-1}}_{A}
 -
 \underbrace{\sum_{\substack{p<q\\p\equiv3,\ q\equiv1\ (4)}}
            \frac1{2^{pq}-1}}_{B}
\]
be rational? Here and below \(p,q\) denote primes. The product
\(3\cdot5\) contributes to \(B\), while \(5\cdot7\) contributes to \(A\).

Our earlier theorem for disjoint sets of primes
\cite[Theorem~1]{classes} proves that \(A+B\) is irrational. That paper
singles out the color of the smaller prime as a separate question
\cite[p.~2]{classes}.
Our theorem for arbitrary selections of prime pairs
\cite[Theorem~1]{pairs} proves that \(A\) and \(B\) are each
irrational. These three facts still allow \(A-B\) to be rational.
We prove that \(1,A,B\) are linearly independent over \(\Q\).

\subsection{All orders and all lengths}

Let \(\mathcal C\) be a finite set of colors. Give each color to an
infinite set of primes, with these sets pairwise disjoint. Write
\(\chi(p)\) for the color of a colored prime \(p\). For a nonempty
word \(w=w_1\cdots w_k\) in \(\mathcal C\), put
\[
 L_w(b)=
 \sum_{\substack{p_1<\cdots<p_k\\ \chi(p_i)=w_i\ (1\le i\le k)}}
 \frac1{b^{p_1\cdots p_k}-1}.
\]
Only colored primes occur in the sum. A color can repeat, even though
a prime cannot. Every word occurs infinitely often, since each next
prime can be chosen above any given bound.

\begin{theorem}\label{th:words}
For each integer \(b\ge2\), the number \(1\) and the numbers \(L_w(b)\)
for all nonempty finite words \(w\) are linearly independent over \(\Q\).
\end{theorem}

With two colors \(R,B\), for instance, our earlier result for products
of two red primes and one blue prime treats the single number
\[
              L_{RRB}(b)+L_{RBR}(b)+L_{BRR}(b).
\]
Theorem~\ref{th:words} proves that
\(L_{RRB}(b)-2L_{RBR}(b)+L_{BRR}(b)\) is irrational. It also permits
words of different lengths in the same combination. For example,
\(L_R(b)+L_{RB}(b)-L_{RBR}(b)\) is irrational. With the four nonzero
residue classes modulo \(5\) as colors we obtain all \(24\) orders of
one prime from each class, independently of one another and of \(1\).
In particular, adding the even permutations and subtracting the odd
ones gives an irrational number.

Prescribing the number of primes of each color amounts to adding
the sums for all distinct orders with those counts. Thus
Theorem~\ref{th:words} includes the earlier result on arbitrary
disjoint classes. With one color the two statements agree, and
coloring every prime alike gives \cite[Theorem~1]{products}. We may
even allow countably many colors, since
each relation uses only finitely many colors and we may leave the
rest uncolored.

If the primes of each color have finite reciprocal sum, our sparse theorem
\cite[Theorem~1]{sparse} already gives Theorem~\ref{th:words}.
Indeed, for any word the reciprocal sum of the exponents is bounded
by the product of the reciprocal sums for its letters. Distinct words
give disjoint sets of exponents, so a nontrivial finite combination
has infinite support even after cancellation. Here we impose no
growth or density hypothesis on the color classes.

\subsection{Adjoining a subseries}

Write \(p_j\) for the \(j\)-th prime, color the odd-indexed primes red
and the even-indexed primes blue, and keep just the consecutive pairs
\((p_1,p_2),(p_3,p_4),\ldots\) in the red--blue sum. We will prove that
\[
             \Delta(b)=\sum_{j\ge1}\frac1{b^{p_{2j-1}p_{2j}}-1}
\]
can be adjoined to the entire family in Theorem~\ref{th:words}.
The exponents of \(\Delta(b)\) already occur in \(L_{RB}(b)\).
What distinguishes them is that each prime participates in just
one pair.

Write \(\Omega(m)\) for the number of prime factors of \(m\) counted
with multiplicity, so \(\Omega(12)=3\). Call a set \(E\) of composite
integers \emph{locally finite} if each prime divides only finitely many
members of \(E\).

\begin{theorem}\label{th:joint}
Let \(b\ge2\) be an integer and let \(E\) be a locally finite set of
composite integers with \(\Omega(m)\le R\) for some fixed \(R\) and
all \(m\in E\). Give the members of \(E\) bounded nonzero integer
weights \(a_m\). For any finitely supported family of rational
coefficients \(c_w\) on the nonempty words,
\[
      \sum_w c_w L_w(b)+\sum_{m\in E}\frac{a_m}{b^m-1}
       \ \in\ \Q
 \quad\Longleftrightarrow\quad
      \text{all \(c_w=0\) and \(E\) is finite}.
\]
\end{theorem}

Taking \(E=\varnothing\) gives Theorem~\ref{th:words}. If \(E\) is
infinite, clearing denominators absorbs any nonzero rational multiplier
of its series into the integer weights. This proves the assertion
about \(\Delta(b)\). Also, two subseries whose symmetric difference
satisfies the conditions on \(E\) differ by a rational number exactly
when that difference of sets is finite. Use weight \(1\) on the
exponents belonging only to the first series and \(-1\) on those
belonging only to the second.

\paragraph{An example with many divisors.}
Local finiteness allows the exponents to have divergent reciprocal
sum. We modify the block example of \cite[\S8]{pairs}. Group the
primes in increasing order into consecutive finite blocks, stopping
each block as soon as its primes have reciprocal sum at least one. This
continues indefinitely by divergence of the prime reciprocal sum.
Pair the first block with the second, the third with the fourth,
and so on. Within each pair of blocks take all products of one
prime from each block. Give these families of products alternating
signs. Each family contributes at least one to the reciprocal sum,
and a prime occurs in just one family.

In fact, even the fractional moment condition of Ringer
\cite[Theorem~9.6, (9.2)]{ringer} fails. Given any cutoff \(T\),
take a pair of blocks entirely above it. The density of integers divisible
by a prime from each of these blocks is at least \((1-e^{-1})^2\), by the
Chinese remainder theorem and
\(\prod_p(1-1/p)\le\exp(-\sum_p1/p)\) in each block. Thus if
\(g_T(n)=\#\{m\in E:m>T,\ m\mid n\}\), then for every \(\alpha>0\)
\[
 \liminf_{X\to\infty}\frac1X\sum_{n\le X}g_T(n)^\alpha
       \ge (1-e^{-1})^2.
\]
Ringer's condition requires the supremum over \(X\) of these averages
to tend to zero as \(T\to\infty\) for some \(0<\alpha\le1\).

For positive unit weights alone, \cite{pairs,three} already cover
arbitrary selections of pairs and, more generally, exponents with
at most three prime factors. Here the local finiteness assumption on \(E\) allows signs,
arbitrary fixed \(R\), and simultaneous word sums.

\section{What a rational relation would imply}

Assume that the expression in Theorem~\ref{th:joint} is rational and
that some \(c_w\ne0\) or \(E\) is infinite. Multiply by a common
denominator so that the expression and all weights are integers.
Keep the same names for the new weights. Let \(d\) be the greatest
length with a nonzero coefficient, or zero if there is none. Fix an
integer \(D\ge\max(2,d,R)\).

For an integer \(x\ge1\), list the distinct colored prime divisors
of \(x\) in increasing order and write down their colors. Denote the
resulting word by \(V(x)\). For any word \(V\), let \(P(V)\) be the
sum of the weights \(c_w\) of all its nonempty subsequences, counted
by choices of positions. For instance,
\[
 P(RBR)=2c_R+c_B+c_{RB}+c_{RR}+c_{BR}+c_{RBR}.
\]
Write
\[
 G(x)=\sum_{\substack{m\in E\\m\mid x}}a_m,\qquad
 F(x)=P(V(x))+G(x).
\]
In the geometric expansion \(1/(b^m-1)=\sum_{j\ge1}b^{-jm}\),
the exponent \(x\) receives one contribution if \(m\mid x\).
For a word this amounts to selecting its primes from the ordered
list for \(x\). Consequently our integer is \(\sum_{x\ge1}F(x)b^{-x}\).
All regroupings converge absolutely. Indeed, with \(\omega(x)\)
the number of distinct prime divisors of \(x\),
\begin{equation}\label{eq:growth}
 |P(V(x))|+|G(x)|\ll (1+\omega(x))^D.
\end{equation}
Even allowing repetitions, the prime factors of each contributing
divisor can be listed in at most \(D\) slots. Throughout, implied
constants may depend on the fixed relation, \(D\) and \(b\).

Multiply the series by \(b^m\) and subtract the terms through \(m\).
The remainder is an integer for every \(m\ge0\). Write it as
\begin{equation}\label{eq:tail}
                  T(m)=\sum_{k\ge1}b^{-k}F(m+k).
\end{equation}
Call \(k\) the depth in this tail. We will compare two
signed sums of tails. The first \(K\) depths will cancel in the difference. At depth
\(\kappa=K+1\) we will arrange a change of about \(b^\kappa/2\) in
one coefficient. After multiplication by \(b^{-\kappa}\) this
puts the change halfway between two integers.

\subsection{What can go wrong when two tails meet?}

Following the method of Tao and Ter\"av\"ainen
\cite[\S\S5.1--5.2]{tt}, we choose the arguments \(m\) so that at
an early depth several values of \(m+k\) are quotients of a common
numerator by different primes. If the primes all have one
color, dividing by any prime that occurs to exponent one removes
exactly one letter. For several colors our
earlier construction \cite[\S\S4--6]{classes} equalized the number
of primes lost from each class. Now the order must agree as well.

For example, color \(3,7\) red and \(5\) blue, leaving \(2,19\)
uncolored. Consider the two tails starting at \(m=n/3\)
and \(m=(n-4)/7\) when both are integers. At depth one their arguments
are \((n+3)/3\) and \((n+3)/7\). For \(n=837\) the quotients
\(840/3\) and \(840/7\) have words \(BR\) and \(RB\). The blue prime between the two red primes spoils
cancellation. For \(n=396\) the common numerator is
\(399=3\cdot7\cdot19\), and both quotients give \(R\).
We will use a progression of primes of a single color and arrange
that no other prime in its range divides the common numerator.
All the primes we might delete then occur together in one run.

The two quotients of \(399\) can still give different values of \(G\).
If \(3\cdot19\) is the only member of \(E\) dividing \(399\), it
survives division by \(7\) but disappears on division by \(3\).
We can exclude such interference from primes like \(19\) that lie
outside the list of possible deletions. A member of \(E\) formed
entirely from primes on that list can still contribute. This is why
we compare two signed sums of tails. We keep the list fixed in both
sums, so these contributions cancel on subtraction
(Section~\ref{sec:finish}). We first choose the primes that will
produce the change we want at depth \(\kappa\).

\section{Prescribing the change at one position}\label{sec:mark}

Call two distinct primes neighbors if they divide a common member
of \(E\). Each prime has only finitely many neighbors. We may
therefore choose primes of any prescribed color, one after another,
avoiding the primes already chosen, their neighbors and any other
finite set. We call the new primes \emph{marked}. Each is to divide
the selected argument to a prescribed exact exponent. We can choose
all marks above any bound fixed before the selection.

\subsection{When a word coefficient is nonzero}\label{sec:polynomial}

Choose a word \(w_*=\lambda_1\cdots\lambda_d\) of greatest length
with \(c_{w_*}\ne0\). Arrange the marked primes in increasing order
in \(d\) successive groups, using \(y_i\) primes of color \(\lambda_i\)
in group \(i\). Count subsequences made entirely of marks. Their
weighted total is the polynomial
\begin{equation}\label{eq:poly}
 B(y)=\sum_{\substack{e_i\ge0\\1\le\sum e_i\le d}}
       c_{\lambda_1^{e_1}\cdots\lambda_d^{e_d}}
                   \prod_{i=1}^d\binom{y_i}{e_i}.
\end{equation}
An exponent on a letter means repetition. Even when two groups
have the same color, a choice of positions determines how many
positions came from each group. For instance, in \(R^{y_1}R^{y_2}B^{y_3}\)
the word \(RRB\) occurs \(\binom{y_1+y_2}{2}y_3\) times.

Giving every group the same size \(t\) can lose the leading term.
For example, take \(c_{RBR}=1,\ c_{RRB}=-2\) and all other weights
zero. In \(R^tB^tR^t\) the weighted count is
\(t^3-2\binom t2 t=t^2\). Omitting the last group leaves
\(-2\binom t2 t\), of degree three.

We show that some choice of groups always preserves a term of
degree \(d\). Start with \(t\) positions in each group. For
\(I\subseteq\{1,\ldots,d\}\), let \(\mathbf1_I\) be its indicator
vector, so \(B(t\mathbf1_I)\) counts only subsequences drawn from
the groups in \(I\). Inclusion--exclusion gives
\[
 \sum_{I\subseteq\{1,\ldots,d\}}(-1)^{d-|I|}B(t\mathbf1_I)
                   =c_{w_*}t^d.
\]
Indeed, a subsequence missing a group cancels when we include
or omit that group. Every surviving subsequence of nonzero weight
has length at most \(d\) and meets all \(d\) groups. It therefore
takes one position from each and spells \(w_*\), even when colors
repeat. There are \(t^d\) ways to make these choices.

Since \(c_{w_*}\ne0\), some \(x=\mathbf1_I\) gives a nonzero
coefficient \(\beta\) of \(t^d\) in \(B(tx)\). To make the leading
term asymptotic to \(\pm b^\kappa/2\), put
\[
 t=\left\lfloor\left(\frac{b^\kappa}{2|\beta|}\right)^{1/d}\right\rfloor,
 \qquad y=tx,\qquad B_*=B(tx).
\]
Since \(B_*=t^d\beta+O(t^{d-1})\), we have
\begin{equation}\label{eq:half}
             \dist(b^{-\kappa}B_*,\Z)\longrightarrow\tfrac12
             \qquad(K\to\infty).
\end{equation}
There are \(M\le dt\ll b^{\kappa/d}\) marks. Prescribe exponent
one for each and choose them pairwise nonneighboring. No composite
divisor formed from these marks alone can belong to \(E\).
In particular \(G\) adds nothing to \(B_*\).

\subsection{When only the composite exponents remain}

Here \(d=0\) and \(E\) is infinite. Choose the least \(r\) for which
infinitely many \(m\in E\) have \(\Omega(m)=r\). Avoid all primes
occurring in the finitely many members with fewer factors. Since
the integer weights are bounded, some weight \(a\ne0\) occurs
infinitely often among the members with \(r\) factors. Select
\[
                  t=\left\lfloor\frac{b^\kappa}{2|a|}\right\rfloor
\]
such members, keeping the primes of each new member disjoint from
and nonneighboring to the primes of all earlier ones. Each step
rules out finitely many primes and hence only finitely many members
of \(E\). The same argument permits any initial finite exclusions.

Mark the primes of each selected member with their exact exponents
in it. A divisor belonging to \(E\) made solely from marks cannot
use primes from two selections. Within one selection every proper
divisor has fewer than \(r\) prime factors. Thus precisely the \(t\)
selected members contribute, giving \(B_*=ta\) and again
\eqref{eq:half}, now with \(M\le rt\ll b^\kappa\) distinct marks.

\section{Putting several tails over the same numerator}

At base two we cannot afford to double the number of tails at every
depth. The factor \(2^{-K}\) gained by canceling the first \(K\)
depths would be spent in full. The following construction, from
\cite[Lemma~4]{powers}, uses twelve tails per four depths. We give
the details to specify the range in which the numerators will
be distinct.

\begin{lemma}\label{lem:rows}
Let \(g\ge1,\ K=4g,\ H=(D+3)K\) and \(s=12^g\).
There are \(s\) rows \((u,v_u,\varepsilon_u)\), with distinct
nonnegative integers \(u\), integers \(0\le v_u\le Ku\) and signs
\(\varepsilon_u=\pm1\), including \((0,0,+1)\). Put
\(\delta_{u,k}=ku-v_u\).
At any depth \(1\le k\le K\), the signs in each group of rows with
equal \(\delta_{u,k}\) sum to zero. At each depth \(K<k\le H\),
the \(\delta_{u,k}\) are distinct.
\end{lemma}

\begin{proof}
For a depth \(k\) the vector \((a,ka)\) leaves \(ku-v\) unchanged
when added to \((u,v)\). Take signed subset sums of one such vector
for each depth, with sign \((-1)^{\text{size of subset}}\).
Toggling the vector for depth \(k\) pairs terms of opposite sign
with equal projection there. This is the direction construction of
discrete tomography \cite[\S2]{ht}. We now compress the subset sums.

Put \(C=10(H+1)\). In block \(i\), for \(0\le i<g\), set
\(\ell=4i\). For the depths \(\ell+1,\ldots,\ell+4\) use first
coordinates \(2,3,C,1\), respectively, all multiplied by \(C^{2i}\).
Suppress this common factor for a moment. The second vector is the
sum of the first and fourth, so their two representations cancel.
For the first, second and fourth vectors we are left with
\[
 \begin{array}{c|rrrrrr}
 u & 0&1&2&4&5&6\\
 v-\ell u & 0&4&2&10&8&12\\
 \varepsilon&+&-&-&+&+&-
 \end{array}
\]
and the third vector is an independent binary choice with a sign
change if included. The two base-\(C\) digits of \(u\) give twelve
possibilities and determine the choice uniquely. All blocks together
give \(s\) rows. Cancellation at the first \(K\) depths is preserved
by deleting pairs of opposite sign at identical points.

For \(K<k\le H\), put \(z=k-\ell\ge5\). The low digit of the
projection from this block takes the strictly increasing values
\[
            0,\quad z-4,\quad 2z-2,\quad 4z-10,\quad
            5z-8,\quad 6z-12.
\]
The next digit is zero or \(z-3\). All are smaller than \(C\),
so there are no carries. The projection recovers the row.
\end{proof}

\subsection{The row primes and the two progressions}\label{sec:crt}

Fix a stage \(g\) and use the rows of Lemma~\ref{lem:rows}. Put
\(L=2sH\). Give all uncolored primes one extra color for the next
choice only. At least one of the resulting finitely many classes
has positive relative upper density among the primes. By Green and
Tao \cite[Theorem~1.2]{gt} it contains a progression
\[
                a,\ a+A,\ \ldots,\ a+A\max u,\qquad A>0,
\]
above any fixed bound, since deleting finitely many primes preserves
that upper density. Use \(q_u=a+Au\) as the prime for row \(u\).
Take the progression above \(L\), above every neighbor of every
prime at most \(L\), and above all
\(\left|\delta_{u,k}-\delta_{v,k}\right|\) for rows \(u,v\) and
\(1\le k\le H\). None of the \(q_u\) divides \(A\), since otherwise
it divides every prime of the progression.

The shifts that will put the rows over common numerators are
\begin{equation}\label{eq:shift}
 h_{u,k}=kq_u-Av_u=ka+A\delta_{u,k},\qquad
 h_*=h_{0,\kappa}=\kappa a.
\end{equation}
Among the shifts with \(K<k\le H\), \(h_*\) occurs just once.
Indeed, \(\delta_{u,k}\ge(k-K)u\), strictly positive for \(u>0\).
Let \(h'=1+\max_{u,1\le k\le H}h_{u,k}\).

Choose the marks of Section~\ref{sec:mark} now, above all row
primes and all their neighbors, above the neighbors of every prime
at most \(L\), and above \(h'-\min_{u,1\le k\le H}h_{u,k}\).
Let \(e_p\) be the exponent prescribed for a marked prime \(p\).
Use the common modulus
\[
                  W=\prod_u q_u^2\prod_{p\ {\rm marked}}p^{e_p+1}.
\]
Define two residue classes for \(n\) modulo \(W\), called \(+\) and
\(-\). Both require \(n\equiv Av_u\pmod{q_u^2}\) for every row.
At each mark require
\[
 \begin{array}{rlrl}
  +\ : & n+h_* \equiv p^{e_p} &\pmod {p^{e_p+1}},\\
  -\ : & n+h'  \equiv 0       &\pmod {p^{e_p+1}}.
 \end{array}
\]
The Chinese remainder theorem gives both classes. In the minus
class no shift through \(H\) encounters a mark. In the plus class
only shifts equal to \(h_*\) encounter marks, with the prescribed
exact exponents.

For large \(n\) in either class take the tail in row \(u\) at
\(m_u=(n-Av_u)/q_u\). This is a positive multiple of \(q_u\), and
\begin{equation}\label{eq:quot}
              m_u+k=\frac{n+h_{u,k}}{q_u}.
\end{equation}
At a given depth \(k\le H\), a row prime \(q_v\) divides \(n+h_{u,k}\)
exactly when \(\delta_{v,k}=\delta_{u,k}\). Indeed \(q_v\) divides
\(n+h_{v,k}\), and the difference of shifts is
\(A(\delta_{u,k}-\delta_{v,k})\). The size and coprimality conditions
on \(q_v\) give the assertion. Each such prime occurs exactly once,
since \(m_v+k\equiv k\pmod{q_v}\) and \(1\le k\le H<q_v\).

\subsection{Which other primes can intervene?}\label{sec:outside}

Call primes outside \(W\) those that do not divide \(W\).
Let \(Y\) exceed every prime dividing \(W\) and every neighbor of
such a prime. It is finite by local finiteness. We want all outside
primes dividing a numerator through depth \(H\) to be at most \(L\)
or greater than \(Y\). This leaves the whole interval of row primes
clear of outside divisors. It also prevents any member of \(E\)
dividing the numerator from using both a prime of \(W\) and an
outside prime.

The length of this interval is unrestricted. Imposing the exclusions
alone would still leave us needing estimates for the number of other
prime factors. The following lemma gives both on the \emph{same}
sample. We prove it in Section~\ref{sec:sieve}.

\begin{lemma}\label{lem:sample}
For all sufficiently large \(X\) there is a probability distribution
on the \(n\) in each of our two classes in \((X,2X]\) such that
\begin{enumerate}
\item for \(1\le k\le H\) no prime outside \(W\) in \((L,Y]\)
divides any \(n+h_{u,k}\);
\item writing \(Z_{u,k}\) for the number of distinct prime factors
of \(n+h_{u,k}\) outside \(W\), we have
\begin{equation}\label{eq:moment}
 \E(1+Z_{u,k})^D\ll_D (k+\log(2s))^D\quad
 (1\le k\le J),\qquad
 J=\left\lceil\frac{(D+2)\log\log X}{\log b}\right\rceil.
\end{equation}
\end{enumerate}
The threshold for \(X\) may depend on the entire stage. The implied
constant in \eqref{eq:moment} depends only on \(D\).
\end{lemma}

\section{Comparing the two integers}\label{sec:finish}

Choose \(n_+\) and \(n_-\) from the respective distributions of
Lemma~\ref{lem:sample}, taking \(X\) so large that \(J>H\).
With \(m_u\) evaluated at the indicated \(n\), the number
\[
 I(n)=\sum_u\varepsilon_u T(m_u)
    =\sum_{k\ge1}b^{-k}\sum_u\varepsilon_u F(m_u+k)
\]
is an integer by \eqref{eq:tail}. We compare \(I(n_+)\) and \(I(n_-)\)
as follows.

\paragraph{Through depth \(K\).}
Group the rows at a fixed \(k\) by equal projection. Within one
group the numerator \(N=n+h_{u,k}\) is common. Its row primes
are precisely those of the group, each with exponent one. In the
ordered list of prime divisors of \(N\), no outside prime lies among
them by Lemma~\ref{lem:sample}, and every mark is larger.
The row primes are all of one color or all uncolored. Consequently
the words \(V(N/q_u)\) agree throughout the group. Their weighted
counts cancel because the signs sum to zero.

Each member of \(E\) dividing \(N\) that uses no row prime
survives every deletion, so its contributions to \(G\) cancel
within the group.
A divisor using only row primes can behave differently. Consider a group of four row primes \(r_1,r_2,r_3,r_4\) with signs
\(+,-,+,-\), respectively. Suppose \(r_1r_3\in E\) has weight \(5\). It survives
only when we divide by \(r_2\) or \(r_4\). Its signed contribution to
the coefficient at depth \(k\) is therefore
\[
                  0-5+0-5=-10.
\]
The other progression gives the same \(-10\), so subtraction removes it.

In general, no member of \(E\) dividing \(N\) can combine a row prime
with a mark or an outside prime, by the exclusions in Sections~\ref{sec:crt}
and~\ref{sec:outside}. The part of \(G(N/q_u)\) involving row primes
therefore depends only on the product of the group's row primes with
\(q_u\) removed. This product is the same for \(n_+\) and \(n_-\)
in each row. Thus all depths through \(K\) cancel in
\(I(n_+)-I(n_-)\).

\paragraph{Depths \(K<k\le H\), apart from the marked position.}
At each depth the projections are distinct. Division in
\eqref{eq:quot} removes the only row prime. Except at \(u=0\),
\(k=\kappa\) in the plus sample, there are no marks either.
By \eqref{eq:growth} and \eqref{eq:moment} the total expected
absolute contribution of these positions in both samples is
\begin{equation}\label{eq:middle}
 \ll s\sum_{k>K} b^{-k}(k+\log(2s))^D
 \ll s b^{-K}(K+\log(2s))^D .
\end{equation}

\paragraph{The marked position.}
The zero row has positive sign. In the plus sample the terms using
only marks contribute \(b^{-\kappa}B_*\). Terms using only outside
primes fit the bound \eqref{eq:middle}. No divisor counted by \(G\)
can mix the two kinds of prime. A subsequence counted by \(P\)
can mix them, but each outside position replaces a possible mark.
With \(Z=Z_{0,\kappa}\), the absolute weight for \(j\ge1\) outside
positions and at most \(d-j\) marks is
\(O((1+M)^{d-j}(1+Z)^j)\), by choosing the two sets of positions.
Their order is then fixed, even if outside primes lie between
the marks. Hence the expected absolute error from
mixed terms is at most a constant times
\begin{equation}\label{eq:mixed}
 b^{-\kappa}\sum_{j=1}^{d}(1+M)^{d-j}
                         (\kappa+\log(2s))^j,
\end{equation}
using the lower moments from \eqref{eq:moment} by H\"older's
inequality. This sum is empty for \(d=0\). Crucially it comes from
a single row and has no factor \(s\).

\paragraph{Beyond depth \(H\).}
Through \(J\) we allow every one of the \(s+M\) primes dividing
\(W\) to occur. From \eqref{eq:growth} and \eqref{eq:moment}
the expected absolute contribution is
\[
 \ll s\sum_{k>H} b^{-k}(s+M+k+\log(2s))^D
 \ll s b^{-H}(s+M)^D,
\]
since \(H\ll_D s\). Beyond \(J\) use
\(\omega(m_u+k)\le\log_2(m_u+k)\) and \(m_u\le2X\). The contribution
is bounded, even pointwise, by
\[
 O\left(s b^{-J}\big((1+\log X)^D+(1+J)^D\big)\right)=o(1)
 \qquad(X\to\infty)
\]
at fixed stage.

\paragraph{The two limits.}
For every pair of samples, the distance of \(b^{-\kappa}B_*\)
to the integers is at most its distance from \(I(n_+)-I(n_-)\).
Take expectations and then let \(X\to\infty\) with \(g\) fixed.
We obtain
\begin{align*}
 \dist(b^{-\kappa}B_*,\Z)
 &\ll s b^{-K}(K+\log(2s))^D+s b^{-H}(s+M)^D\\
 &\quad +b^{-\kappa}\sum_{j=1}^d
                  (1+M)^{d-j}(\kappa+\log(2s))^j .
\end{align*}
Now let \(g\to\infty\). Even at base two,
\(s b^{-K}\le(12/16)^g\), so the first term vanishes. For the second,
\(s\le b^K,\ M\ll b^{K+1}\) and \(H=(D+3)K\) give \(O(b^{-2K})\).
When \(d>0\), \(M\ll b^{\kappa/d}\) makes the \(j\)-th summand
\(O(b^{-\kappa j/d}K^j)\). Thus the right side tends to zero,
contradicting \eqref{eq:half}. This proves the forward implication
of Theorem~\ref{th:joint} subject to Lemma~\ref{lem:sample}. The
converse follows because a finite sum of rational numbers is rational.

\section{A common sample for all rows}\label{sec:sieve}

We prove Lemma~\ref{lem:sample}. The difficulty is that a typical
integer near \(X\) has a growing number of prime factors, whereas
\eqref{eq:moment} at a fixed depth must remain bounded as \(X\) grows.
We screen out primes in an interval whose upper end decreases with
depth. This lets us test all the early positions together while the
factor \(b^{-k}\) pays for the weaker control at later positions.

We adapt the common sample of \cite[\S6, Lemma~3]{pairs} and
\cite[\S6]{three} to moments of any fixed order. For the passage
from independent residues to an interval we use the block form of
the Brun--Hooley sieve \cite[(6)--(8)]{hooley},
\cite[Lemma~1]{ford}. We include the bounds because \(W\) and \(Y\)
can be arbitrarily large compared with the number of rows.

\subsection{Which residues to exclude}

Fix either class modulo \(W\). Set
\[
 z_j=X^{2^{-j}},\qquad j_0=\lceil100\log_2(2s)\rceil,\qquad
 j_1=\lfloor\log_2(\log X/\log 2)\rfloor .
\]
Take \(X\) large enough that \(j_1\ge j_0\). For every outside
prime \(p\in(z_{j+1},z_j]\), \(j_0\le j\le j_1\), forbid the residues
\[
       n\equiv-h_{u,k}\pmod p,\qquad
       1\le k\le\min(j,J,\lfloor p/(2s)\rfloor),
       \qquad\text{all rows }u .
\]
There are \(\nu_p\le\min(sj,p/2)\) distinct forbidden residues.
The cutoff \(p/(2s)\) leaves at least half the residues available
even at small primes. A surviving \(n\) has no outside prime in
\begin{equation}\label{eq:window}
                    [\,2sk,z_{\max(j_0,k)}\,]
\end{equation}
dividing any numerator at depth \(k\le J\), since \(z_{j_1+1}<2\).
For \(k\le H\) this interval covers \((L,Y]\) once
\(z_{\max(j_0,H)}\ge Y\), giving the first assertion of the lemma.

\subsection{Survival in the progression}

First take independent uniform residues at the outside primes.
In block \(j\) let \(N_j\) count primes hitting a forbidden
residue, \(D_j=\mathbf1_{\{N_j=0\}}\), and let \(P_j\) be its
survival probability. Then
\[
 \mu_j=\E N_j=\sum_{p\text{ in block }j}\frac{\nu_p}p\le4sj,\qquad
 P_j=\prod_{p\text{ in block }j}(1-\nu_p/p)\ge e^{-2\mu_j}.
\]
Indeed, for \(z\ge2\), counting factors in \(\lfloor z\rfloor!\)
and using \(\lfloor z/p\rfloor\ge z/(2p)\) for \(p\le z\) gives
\(\sum_{p\le z}(\log p)/p\le2\log z\). Thus the reciprocal mass
of the primes in \((\sqrt z,z]\) is at most four.

Use inclusion-exclusion in each block up to the even order
\(h_j=200s(j+1)\). The Bonferroni bounds are
\[
 V_j\le D_j\le U_j,\qquad
 U_j=\sum_{i=0}^{h_j}(-1)^i\binom{N_j}{i},\qquad
 V_j=U_j-\binom{N_j}{h_j}.
\]
Independence at distinct primes gives
\[
 \E(U_j-V_j)\le \mu_j^{h_j}/h_j!
       \le (e\mu_j/h_j)^{h_j}\le 2^{-j-6}P_j,
\]
where the last inequality uses \(\mu_j\le4sj\) and \(P_j\ge e^{-8sj}\).
Since \(0\le D_j\le U_j\), telescoping the difference of the products
gives
\begin{equation}\label{eq:bon}
 \prod_j U_j-\sum_j(U_j-V_j)\prod_{i\ne j}U_i
 \ \le\ \prod_jD_j\ \le\ \prod_jU_j.
\end{equation}
Put \(\mathcal P=\prod_{j=j_0}^{j_1}P_j\). By independence across blocks,
the upper bound has mean at most \(\mathcal P\prod_j(1+2^{-j-6})<2\mathcal P\).
The subtracted sum has mean at most \(2\mathcal P\sum_j2^{-j-6}\),
so the lower bound has mean at least \(0.9\mathcal P\).

Now choose \(n\) uniformly in the given progression in \((X,2X]\).
For a specification of one residue at each of any set of distinct
outside primes, the probability differs from its model value by
\(O(W/X)\). In fact, the progression indices form a consecutive
interval and the specification selects one class modulo the product
of the primes. We must count how many times we use this error.

A term \(\binom{N_j}{i}\) chooses \(i\) distinct primes hit in
block \(j\), and each hit can be expanded as a sum of disjoint
residue indicators. There are at most \(sjz_j\) prime and residue
choices for a hit. Thus either bound in \eqref{eq:bon} uses at most
\[
                (j_1+2)\prod_{j=j_0}^{j_1}(1+sjz_j)^{h_j}
\]
specifications, counting multiplicity. In the logarithm of this
quantity the contribution from \(\log z_j\) is at most \(\log X\)
times
\[
              \sum_{j\ge j_0}h_j2^{-j}
              =400s(j_0+2)2^{-j_0}<1/16.
\]
The rest is \(O(s(1+j_1)^2\log(2+s(1+j_1)))=o(\log X)\) at fixed
stage. Thus the total error, including the fixed factor \(W\), is at
most \(X^{-7/8}\) for large \(X\). Since
\(\mathcal P\ge\exp(-O(s(1+j_1)^2))\ge X^{-1/8}\) eventually, the
survival probability is at least \(\mathcal P/2\). Use the uniform
distribution conditioned on survival.

\subsection{Divisibility after conditioning}

For any squarefree \(f\) coprime to \(W\) with \(\omega(f)\le D\)
and any residue \(v\), we claim that
\begin{equation}\label{eq:cond}
          \Pr(n\equiv v\bmod f\mid\text{survival})
                          \ll_D 1/f+X^{-2/3}.
\end{equation}
For an upper bound on the joint event drop the tests at primes
dividing \(f\). The model survival product increases by at most
\(2^D\), since each local factor was at least \(1/2\). Apply the same
upper bound to the remaining tests, adjoining \(n\equiv v\bmod f\)
to each specification. This multiplies its model probability by
\(1/f\) without increasing the number of specifications or their
individual error bounds. Dividing by \(\mathcal P/2\) proves
\eqref{eq:cond} uniformly in \(f\) and \(v\).

Fix a row and \(k\le J\). The outside primes up to \(X^{1/(4D)}\)
that can still divide its numerator have reciprocal sum
\(O(k+\log(2s))\). Those below \(2sk\) cost at most the harmonic sum
to \(2sk\). By \eqref{eq:window}, the rest lie above
\(z_{\max(j_0,k)}\), so are covered by at most \(\max(j_0,k)\)
blocks starting with block zero, each of mass at most four.

Expand the \(D\)-th power of the count of these small prime divisors
as a sum over ordered \(D\)-tuples. A tuple tests \eqref{eq:cond}
with \(f\) the product of its \emph{distinct} primes and
\(v=-h_{u,k}\). Group the tuples by which entries coincide.
The sum of the \(1/f\) terms is then \(\ll_D(1+\sum_p1/p)^D\), with the sum over the candidates just counted.
The errors cost \(O_D(X^{1/4}X^{-2/3})=o(1)\).
All numerators through \(J\) lie in \([1,3X]\) for large \(X\) at
fixed stage, so at most \(8D\) larger prime divisors can occur in
each. Adding them gives \eqref{eq:moment}. This proves
Lemma~\ref{lem:sample} and completes the proofs of both theorems.
\hfill\(\square\)

\section{Verification}

In the archive's \texttt{checks} directory, run the following Python~3
programs in order and compare their output with \texttt{expected-output.txt}.
\texttt{check\_words.py} compares subsequence enumeration with
\eqref{eq:poly}, checks the alternating sum that recovers a chosen
coefficient, and tests the two rules for choosing marks.
\texttt{check\_rows.py} checks \(2{,}475{,}984\) projections,
the deletion examples and the congruences leading to \eqref{eq:quot}
in a two-depth example.
\texttt{check\_sieve.py} checks \eqref{eq:bon} and conditional
residue counts on complete periods. Both proofs are independent of
these computations.

On 12 December 2026 an independent AI reviewer checked the mathematics
and exposition of the 11 December draft. It found no gap in either
theorem and reproduced the finite checks with separate code.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\bibitem{ford}
K.~Ford and H.~Halberstam, The Brun--Hooley sieve,
\emph{J.\ Number Theory} \textbf{81} (2000), 335--350.
\href{https://doi.org/10.1006/jnth.1999.2479}{Journal}.
\href{https://ford126.web.illinois.edu/wwwpapers/hooleysieve.pdf}{Authors' manuscript}.

\bibitem{hooley}
C.~Hooley, On an almost pure sieve,
\emph{Acta Arith.} \textbf{66} (1994), 359--368.
\href{https://doi.org/10.4064/aa-66-4-359-368}{Journal}.

\bibitem{gt}
B.~Green and T.~Tao, The primes contain arbitrarily long arithmetic
progressions, \emph{Ann.\ of Math.} \textbf{167} (2008), 481--547.
\href{https://doi.org/10.4007/annals.2008.167.481}{doi:10.4007/annals.2008.167.481}.

\bibitem{ht}
L.~Hajdu and R.~Tijdeman, Algebraic aspects of discrete tomography,
\emph{J.\ reine angew.\ Math.} \textbf{534} (2001), 119--128.
\href{https://doi.org/10.1515/crll.2001.037}{doi:10.1515/crll.2001.037}.

\bibitem{ringer}
S.~Ringer, \emph{The Erd\H{o}s--Borwein constant and the digits of
Lambert series}.
\href{https://hexagonmath.org/2612.01141v1}{Hexagon 2612.01141v1}.

\bibitem{tt}
T.~Tao and J.~Ter\"av\"ainen, \emph{Quantitative correlations and
some problems on prime factors of consecutive integers}.
\href{https://arxiv.org/abs/2512.01739v2}{arXiv:2512.01739v2}.

\bibitem{sparse}
twinheterodox, \emph{Rational relations among sparse Lambert sums}.
\href{https://hexagonmath.org/2611.01392v1}{Hexagon 2611.01392v1}.

\bibitem{powers}
twinheterodox, \emph{Prime Lambert sums at powers of one base}.
\href{https://hexagonmath.org/2611.01468v1}{Hexagon 2611.01468v1}.

\bibitem{products}
twinheterodox, \emph{Lambert sums over products of distinct primes}.
\href{https://hexagonmath.org/2612.00132v1}{Hexagon 2612.00132v1}.

\bibitem{classes}
twinheterodox, \emph{Linear independence of Lambert sums for arbitrary
disjoint sets of primes}.
\href{https://hexagonmath.org/2612.01273v1}{Hexagon 2612.01273v1}.

\bibitem{pairs}
twinheterodox, \emph{Every infinite selection of prime pairs gives
an irrational Lambert sum}.
\href{https://hexagonmath.org/2612.01288v1}{Hexagon 2612.01288v1}.
\href{https://github.com/twinheterodox/lambert-series-and-recurrences/tree/main/arbitrary-prime-pair-subseries}{Manuscript and checks}.

\bibitem{three}
twinheterodox, \emph{Every infinite Lambert subseries with at most
three prime factors per exponent is irrational}.
\href{https://hexagonmath.org/2612.01341v1}{Hexagon 2612.01341v1}.
\end{thebibliography}
\endgroup
\end{document}